\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,booktabs,microtype,longtable}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\U}{\mathsf U}
\newcommand{\D}{\mathsf D}
\newcommand{\w}[1]{\ensuremath{\mathsf{#1}}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\des}{\operatorname{des}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}

\allowdisplaybreaks
\title[Alternating bottom rows in interlacing triangles]{Alternating Bottom Rows in Interlacing Triangles}
\author{John Adrian Newman}
\address{John Adrian Newman, Independent Researcher}
\date{9 December 2026}
\begin{document}
\begin{abstract}
An interlacing triangle of size $n$ is a filling of rows of lengths $1,\dots,n$ with the labels $1,\dots,n(n+1)/2$, each used once, in which every entry above the bottom row lies strictly between its two lower neighbours. Let $C_n(s)$ be the number of such triangles whose bottom row has ascent--descent word $s$. We study the conjecture that the two alternating words are the only maximizers of $C_n$. For the strips formed by the lowest $h$ rows we prove the corresponding statement for $h=2,3,4$ and every width; more strongly, complementing the part of the word after any repeated letter strictly increases the count. The proof for $h=4$ uses a finite certificate in exact rational arithmetic. For full triangles we prove that the two monotone words are the only minimizers, decompose $C_n(s)$ into a multiple of the ordinary descent number and nonnegative even layers, and connect all triangles with a given bottom word by two local moves. Exact enumeration verifies the conjecture for $n\le 10$ and gives $208281207764672005131064950713344$ triangles of size nine, which differs from the value listed in the OEIS; a sampling estimate that uses no counting recurrence supports the new value. Several natural strengthenings of the conjecture are shown to fail. The conjecture itself remains open.
\end{abstract}
\maketitle

\section{Introduction}
Let $N=n(n+1)/2$. An \emph{interlacing triangle} of size $n$ is an array $(T_{r,j})_{1\le j\le r\le n}$ that uses each label $1,\dots,N$ once and satisfies
\begin{equation}\label{eq:interlace}
\min(T_{r+1,j},T_{r+1,j+1})<T_{r,j}<\max(T_{r+1,j},T_{r+1,j+1})\qquad(1\le j\le r<n).
\end{equation}
Counting these arrays is a problem of Kimberling \cite{Kimberling}; the totals form sequence A347608 of the OEIS \cite{OEIS}. If the bottom row increases, then so does every row, and the arrays are the shifted standard tableaux of staircase shape, counted by A003121.

The \emph{bottom word} $s=s_1\cdots s_{n-1}$ has $s_j=\U$ if $T_{n,j}<T_{n,j+1}$ and $s_j=\D$ otherwise. Let $C_n(s)$ be the number of interlacing triangles with bottom word $s$. Reflected triangles are counted separately.
\begin{conjecture}\label{conj:main}
For every $n\ge2$ the words $\w{UDUD}\cdots$ and $\w{DUDU}\cdots$ are the only maximizers of $C_n$.
\end{conjecture}
Boran \cite{Boran} observed this for $2\le n\le8$. For ordinary permutations the analogous statement is the theorem of Niven \cite{Niven} and de Bruijn \cite{deBruijn70}. We do not prove Conjecture~\ref{conj:main}. Our results are the following.

\smallskip
\emph{Strips.} For $2\le h\le n$ let $N_h=hn-h(h-1)/2$ and let $C_{h,n}(s)$ count the labelled fillings of rows of lengths $n-h+1,\dots,n$ with labels $1,\dots,N_h$ used once, satisfying \eqref{eq:interlace} and having bottom word $s$, so that $C_{n,n}=C_n$. A \emph{defect} of $s$ is an index $j$ with $s_j=s_{j+1}$, and its \emph{repair} is
\[R_j(s)=s_1\cdots s_j\,\cl{s_{j+1}\cdots s_{n-1}},\]
where the bar exchanges $\U$ and $\D$. The repair removes the defect $j$ and changes no other defect location.
\begin{theorem}\label{thm:strips}
Let $h\in\{2,3,4\}$ and $n\ge h$. Then $C_{h,n}(R_j(s))>C_{h,n}(s)$ for every word $s$ and every defect $j$ of $s$. Consequently the two alternating words are the only maximizers of $C_{h,n}$.
\end{theorem}
For $h=2$ this reduces to a classical inequality for permutations. For $h=n$ the stronger statement about every defect is false in general (Proposition~\ref{prop:arbitrary}).

\emph{Full triangles.} Theorem~\ref{thm:layers} writes $C_n(s)=A_n\beta_n(s)+\sum_{k=2}^{n-1}D_{n,k}(s)$, where $A_n$ is the increasing-bottom count, $\beta_n(s)$ is the number of permutations with word $s$, and each $D_{n,k}(s)$ is a nonnegative even integer. It follows that the two monotone words are the only minimizers for $n\ge3$. Theorem~\ref{thm:connected} connects all triangles with a given bottom word by two kinds of local moves, with a polynomial bound on the diameter. Section~\ref{sec:gaps} studies the polynomial obtained by fixing the gaps between the bottom labels.

\emph{Enumeration.} Theorem~\ref{thm:ten} establishes Conjecture~\ref{conj:main} for $n\le10$. We also find that the OEIS value for size nine appears to be wrong (Section~\ref{sec:nine}).

\emph{Limits.} Section~\ref{sec:limits} collects counterexamples to stronger comparisons. They show which quantities a proof of Conjecture~\ref{conj:main} cannot hold fixed.

\subsection*{Relation to earlier work}
The decomposition of interlacing triangles into linear extensions of posets is due to Sidoli \cite{Sidoli}. Howe, Huffman, Kohlmeyer and Kruer \cite{Howe} give a formula for the unrestricted total and also describe the threshold recurrence of Section~\ref{sec:enum}. An undergraduate project of Jiang and Sokolovi\'c \cite{JS} studied the same totals. The signed identity behind Theorem~\ref{thm:layers} is a consequence of known results on generalized Gelfand--Tsetlin patterns, for which Inoue \cite{Inoue} gives sign-reversing maps that preserve row multisets. The expansion in Section~\ref{sec:gaps} extends Postnikov's formula for the volume of the Gelfand--Tsetlin polytope \cite[Theorem~15.1]{Postnikov} from increasing to arbitrary bottom orders. Among all acyclic orientations of a bipartite graph, the bipartite ones maximize the number of linear extensions \cite{Stachowiak,Iriarte}. That theorem does not apply to the graph that joins each entry to its two lower neighbours, because \eqref{eq:interlace} excludes the bipartite orientations. We have not found Theorem~\ref{thm:strips} for $h=3,4$, the minimum theorem, or Theorem~\ref{thm:connected} in the literature, but we make no claim of priority.

\section{Preliminaries}\label{sec:prelim}
Replacing each label $x$ by $N_h+1-x$ gives $C_{h,n}(s)=C_{h,n}(\cl s)$. Reflecting each row reverses and complements the word. Hence
\begin{equation}\label{eq:sym}
C_{h,n}(s)=C_{h,n}(\cl s)=C_{h,n}(s^{\mathrm{rev}})=C_{h,n}(\cl{s^{\mathrm{rev}}}).
\end{equation}
Fill the $N_h$ cells with independent uniform real numbers in $(0,1)$. Almost surely the values are distinct, and each total order of them has probability $1/N_h!$. Therefore $C_{h,n}(s)/N_h!$ is the volume of the set of real fillings that satisfy \eqref{eq:interlace} and have bottom word $s$. We write $I(x,y)$ for the open interval between $x$ and $y$.

Write $b=(b_1,\dots,b_n)$ for the bottom row and $a=(a_1,\dots,a_{n-1})$ for the row above it. Given $a$, the entries $b_1,\dots,b_n$ range over independent intervals. The volume of admissible bottom rows is
\begin{equation}\label{eq:kernel}
L_s(a)=\ell_{s_1}(a_1)\prod_{i=1}^{n-2}w_{s_is_{i+1}}(a_i,a_{i+1})\;r_{s_{n-1}}(a_{n-1}),
\end{equation}
where $\ell_\U(x)=r_\D(x)=x$, $\ell_\D(x)=r_\U(x)=1-x$, and
\begin{align*}
w_{\U\U}(x,y)&=(y-x)_+,&w_{\U\D}(x,y)&=1-\max(x,y),\\
w_{\D\D}(x,y)&=(x-y)_+,&w_{\D\U}(x,y)&=\min(x,y).
\end{align*}
If $E(a)$ denotes the volume of the rows of the strip above $a$, then
\begin{equation}\label{eq:transfer}
C_{h,n}(s)=N_h!\int_{(0,1)^{n-1}}E(a)L_s(a)\dd a .
\end{equation}
This holds for every height.

\section{Local improvements}\label{sec:local}
\begin{proposition}\label{prop:swaps}
Let $2\le h\le n$ and let $u,v$ be words. Whenever the lengths are compatible,
\[C_{h,n}(\w{UU}v)<C_{h,n}(\w{DU}v),\quad C_{h,n}(u\w{UU})<C_{h,n}(u\w{UD}),\quad C_{h,n}(u\w{UUU}v)<C_{h,n}(u\w{UDU}v),\]
and the same holds after exchanging $\U$ and $\D$.
\end{proposition}
\begin{proof}
In the first case the first three bottom entries are $x<y<z$. Exchange $x$ and $y$. The interval for $a_1$ is still $(x,y)$, and the interval for $a_2$ grows from $(y,z)$ to $(x,z)$. All other constraints are unchanged, so this is an injection into the target class. A target filling with $a_2\in(x,y)$ is not in the image. Such a filling exists: choose real bottom values with the target word, including the relative order of the first three entries as specified by the swap, and $a_2$ in that interval, fill the other cells upwards with distinct values in their open intervals, and replace values by ranks.

The second case is the reflection of the first (with the letters exchanged). In the third case the entries are $x<y<z<t$. Exchange $y$ and $z$. The intervals $(x,y),(y,z),(z,t)$ become $(x,z),(y,z),(y,t)$, so the map is again an injection, and target fillings whose first displayed parent lies in $(y,z)$ are missed. Complementation gives the remaining cases.
\end{proof}
Call a word a \emph{survivor} if its first two letters differ, its last two letters differ, and it contains neither $\w{UUU}$ nor $\w{DDD}$. Every maximizer of $C_{h,n}$ is a survivor when $n\ge3$ (the conditions involving two letters apply when they exist).
\begin{proposition}\label{prop:reduction}
For $n\ge4$ there are $2F_{n-2}$ survivors, where $F_1=F_2=1$ are Fibonacci numbers. If $C_n(R_j(s))>C_n(s)$ whenever $s$ is a nonalternating survivor and $j$ is its first defect, then Conjecture~\ref{conj:main} holds at size $n$.
\end{proposition}
\begin{proof}
The defect set of a survivor is a subset of $\{2,\dots,n-3\}$ without two consecutive elements. There are $F_{n-2}$ such sets, and each occurs for two words. Removing an element leaves a set of the same kind, so repeated first-defect repair stays among survivors and ends at an alternating word. A word that is not a survivor is not a maximizer by Proposition~\ref{prop:swaps}.
\end{proof}
In particular the conjecture is immediate for $n\le4$, and the first word not covered by Proposition~\ref{prop:swaps} is $\w{UDDU}$.

\section{Strips of height at most four}\label{sec:strips}
\subsection{Height two}
Reading a strip of height two in the order $b_1,a_1,b_2,a_2,\dots,b_n$ gives a permutation of $2n-1$ labels whose word is $s$ with every letter doubled. So Theorem~\ref{thm:strips} for $h=2$ follows from the next lemma, applied at the two equal letters that meet between the doubled copies of $s_j$ and $s_{j+1}$.
\begin{lemma}\label{lem:perm}
Let $\beta(w)$ be the number of permutations with word $w$. Then $\beta(u\w{UU}v)<\beta(u\w{UD}\cl v)$ for all words $u,v$.
\end{lemma}
\begin{proof}
The weak inequality is classical; see \cite{SYZ,Viennot,ELR}. Let $x\in(0,1)$ be the entry between the two displayed letters. Let $p(x)$ be the volume of admissible entries to its left and $q(x)$ the volume of admissible entries to its right. Then $p$ is strictly increasing and $q$ is strictly decreasing: each is an integral of a positive partial density over $(0,x)$ or $(x,1)$, respectively. Complementing the right part replaces $q(x)$ by $q(1-x)$, and
\[\int_0^1p(x)\bigl(q(1-x)-q(x)\bigr)\dd x=\int_0^{1/2}\bigl(p(1-x)-p(x)\bigr)\bigl(q(x)-q(1-x)\bigr)\dd x>0.\qedhere\]
\end{proof}

\subsection{An identity for heights three and four}\label{sec:identity}
Let $h\in\{3,4\}$. Denote the rows from the bottom by $b,a,c$ and, for $h=4$, $d$. Thus $c_i\in I(a_i,a_{i+1})$ and $d_i\in I(c_i,c_{i+1})$. Integrating out the row $d$ gives the factor $\prod_i|c_i-c_{i+1}|$. Put $\kappa_3(c,c')=1$ and $\kappa_4(c,c')=|c-c'|$.

For a word $u=u_1\cdots u_j$ with $u_j=\U$ define a function $F_u(a,c)$ on $[0,1]^2$ as follows. It is the volume of the cells $b_1,\dots,b_j$, $a_1,\dots,a_{j-1}$, $c_1,\dots,c_{j-1}$ and (for $h=4$) $d_1,\dots,d_{j-1}$, subject to all constraints involving these cells and $a_j=a$, $c_j=c$, with bottom comparisons prescribed by $u$ (the last letter constrains $b_j$ relative to $a_j$), except the constraint that $c_j$ lies between $a_j$ and $a_{j+1}$. For $u_j=\D$ the corresponding volume is $F_{\cl u}(1-a,1-c)$. Let $\mathcal C_h$ be the set of all functions $F_u$ for words ending in $\U$. For $h=3$ they do not depend on $c$. By \eqref{eq:kernel}, $F_\U(a,c)=a$ and
\begin{equation}\label{eq:rec}
F_{u\U}(a',c')=\int_0^1\!\!\int_0^1 \widetilde F(a,c)\,w_{u_j\U}(a,a')\,\one[c\in I(a,a')]\,\kappa_h(c,c')\dd a\dd c,
\end{equation}
where $\widetilde F(a,c)$ is $F_u(a,c)$ if $u_j=\U$ and $F_{\cl u}(1-a,1-c)$ if $u_j=\D$.

For $F\in\mathcal C_h$ put
\begin{equation}\label{eq:moments}
F_0(c)=\int_0^cF(a,c)\dd a,\quad F_1(c)=\int_0^c(c-a)F(a,c)\dd a,\quad F_2(c)=\int_c^1(1-a)F(a,c)\dd a,
\end{equation}
and $\Delta_F(c)=F_2(c)-F_1(1-c)$.
\begin{lemma}\label{lem:join}
Let $s_j=s_{j+1}=\U$, let $F=F_{s_1\cdots s_j}$ and $G=F_{s_{n-1}s_{n-2}\cdots s_{j+1}}$. Then
\[\frac{C_{h,n}(R_j(s))-C_{h,n}(s)}{N_h!}=\int_0^1\bigl(F_0(c)\Delta_G(c)+G_0(c)\Delta_F(c)\bigr)\dd c .\]
\end{lemma}
\begin{proof}
Cut the strip at $c_j=c$. The part to the left of the cut contributes $F(a_j,c)$. Read from right to left, the suffix $s_{j+1}\cdots s_{n-1}$ becomes $\cl{s_{n-1}}\cdots\cl{s_{j+1}}$, whose last letter is $\D$. Hence the right part contributes $G(1-a_{j+1},1-c)$ for $s$. For $R_j(s)$ it contributes $G(a_{j+1},c)$. The two parts are joined by $w_{s_js_{j+1}}(a_j,a_{j+1})$ (with the repaired signs for the repaired word) and the condition $c\in I(a_j,a_{j+1})$. For $s$ the joining factor is $a_{j+1}-a_j=(a_{j+1}-c)+(c-a_j)$ on $a_j<c<a_{j+1}$, so
\[\frac{C_{h,n}(s)}{N_h!}=\int_0^1\bigl(F_0(c)G_1(1-c)+F_1(c)G_0(1-c)\bigr)\dd c.\]
For $R_j(s)$ the factor is $1-\max(a_j,a_{j+1})$, and
\[\frac{C_{h,n}(R_j(s))}{N_h!}=\int_0^1\bigl(F_0(c)G_2(c)+F_2(c)G_0(c)\bigr)\dd c.\]
Substitute $c\mapsto1-c$ in the term $F_1(c)G_0(1-c)$ and subtract.
\end{proof}

\subsection{Height three}
\begin{lemma}\label{lem:mono3}
Every $F\in\mathcal C_3$ is continuous and nondecreasing, vanishes at $0$, and is positive on $(0,1]$.
\end{lemma}
\begin{proof}
This is clear for $F_\U(a)=a$. Integrating $c$ in \eqref{eq:rec} gives the kernel $(a'-a)_+^2$ when $u_j=\U$ and $\min(a,a')|a-a'|$ when $u_j=\D$. The first is nondecreasing in $a'$. In the second case $\widetilde F$ is nonincreasing by induction, hence a positive mixture of indicators of intervals $[0,\theta]$ with $0<\theta\le1$. For such an indicator the output $y\mapsto\int_0^\theta\min(a,y)|a-y|\dd a$ has derivative $2(y-\theta/2)^2$ for $y<\theta$ and $\theta^2/2$ for $y>\theta$. Continuity, positivity and the value at $0$ are clear from the kernels.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:strips} for $h=3$]
By complementation we may assume $s_j=s_{j+1}=\U$. For $F\in\mathcal C_3$ the substitution $a=x-c$ in $F_1(1-c)$ gives
\[\Delta_F(c)=\int_c^1(1-x)\bigl(F(x)-F(x-c)\bigr)\dd x\ge0 .\]
For $0<c<1$ the integrand is positive near $x=c$, because $F(c)>0=F(0)$. So $\Delta_F>0$ on $(0,1)$. Since $F_0,G_0>0$ there as well, Lemma~\ref{lem:join} gives a strict increase. Each repair lowers the number of defects by one, so iterating it leads from any word to an alternating one, and the two alternating words have equal counts.
\end{proof}

\subsection{Height four}
Now $\Delta_F$ can be negative for $F\in\mathcal C_4$, for instance for $F=F_{\w{DU}}$ near $c=0$. We use a weighted version of the argument. Write $f=F_0$, $g=F_1$, $k=F_2$. Carrying out the integration over $a$ in \eqref{eq:rec} shows that the function $F_{u\U}$ depends on $\widetilde F$ only through these moments. For $u_j=\U$ the inner integral is
\[\one[c<a']\bigl(g(c)+(a'-c)f(c)\bigr),\]
and for $u_j=\D$, with the moments of $F_{\cl u}$, it is
\[\one[c<a']\,k(1-c)+\one[c>a']\,a'f(1-c).\]
Multiplying by $|c-c'|$, integrating, and taking moments again gives two linear maps $(f,g,k)\mapsto S(f,g,k)$ and $(f,g,k)\mapsto X(f,g,k)$, for a repeated and for a changed letter respectively. They are written out in Appendix~\ref{app:cert} and have nonnegative kernels; $S$ does not use $k$ and $X$ does not use $g$. The initial triple is
\[\omega=\Bigl(\tfrac{c^2}2,\ \tfrac{c^3}6,\ \tfrac{(1-c)^2(1+2c)}6\Bigr).\]
So the triples of the functions in $\mathcal C_4$ are exactly those obtained from $\omega$ by finite compositions of $S$ and $X$. All of them are polynomial.

For $0\le\theta\le1$ let $P_\theta(x)=x\,\one[x>\theta]$, and let $\delta_\theta$ be the unit mass at $\theta$. Consider three properties of a triple:
\begin{align*}
\text{(M)}\quad& f(c)/c\ \text{is nondecreasing on }(0,1];\\
\text{(G)}\quad& g(c)/c\ \text{is nondecreasing on }(0,1];\\
\text{(T)}\quad& T(t):=\int_t^1c\,\bigl(k(c)-g(1-c)\bigr)\dd c\ge0\ \text{ for }0\le t\le1.
\end{align*}
\begin{lemma}[certificate]\label{lem:cert}
Properties \textup{(M)}, \textup{(G)} and \textup{(T)} hold for the triples
\begin{gather*}
X^iS(P_\theta,0,0),\quad X^iS(0,P_\theta,0),\quad X^i\omega\qquad(0\le i\le3),\\
X^4(P_\theta,0,0),\quad X^4(0,0,\delta_\theta),
\end{gather*}
for every $\theta\in[0,1]$. Moreover, as a function of $(t,\theta)$, each $T(t)$ is positive on the unit square outside finitely many line segments.
\end{lemma}
\begin{proof}
Each of these triples consists of functions that are polynomial in $(c,\theta)$ on the pieces cut out by $c=\theta$ or $c=1-\theta$. The claims become nonnegativity of explicit polynomials with rational coefficients on triangles. This is verified in exact arithmetic as described in Appendix~\ref{app:cert}.
\end{proof}
\begin{proposition}\label{prop:cone}
Every triple obtained from $\omega$ by compositions of $S$ and $X$ satisfies \textup{(M)}, \textup{(G)} and \textup{(T)}, and $T(t)>0$ for almost every $t\in(0,1)$.
\end{proposition}
\begin{proof}
Use induction on the length of the composition. If it has the form $X^i\omega$ or $X^iS\tau$ with $i\le3$, or $X^4\tau$, then $\tau=(f,g,k)$ has the three properties by induction, and $f,g,k\ge0$. The functions in $\mathcal C_4$ vanish at $a=0$ and are bounded continuous, so $f(x)/x$ and $g(x)/x$ tend to $0$ as $x\to0$. Hence
\[f=\int_0^1P_\theta\,\mu(\theta)\dd\theta,\qquad g=\int_0^1P_\theta\,\nu(\theta)\dd\theta,\qquad k=\int_0^1\delta_\theta\,k(\theta)\dd\theta,\]
where $\mu=(f(x)/x)'$ and $\nu=(g(x)/x)'$ are nonnegative polynomials that are not identically zero (the prefix densities are positive on the interior, by the integral kernels). Every composition has one of the listed forms. By linearity its triple is a positive mixture of triples in Lemma~\ref{lem:cert}, and the three properties are preserved by positive mixtures. The last statement follows from Fubini's theorem.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:strips} for $h=4$]
Assume $s_j=s_{j+1}=\U$ and let $F,G$ be as in Lemma~\ref{lem:join}. Put $\varphi(c)=F_0(c)/c$, a nondecreasing polynomial with $\varphi(0)=0$ that is not constant. Let $T_G$ be the function in (T) for $G$. Integration by parts gives
\[\int_0^1F_0(c)\Delta_G(c)\dd c=\int_0^1\varphi(c)\,c\,\Delta_G(c)\dd c=\int_0^1\varphi'(t)\,T_G(t)\dd t>0 .\]
The second term in Lemma~\ref{lem:join} is positive for the same reason. The statement on maximizers follows as for $h=3$.
\end{proof}
For $h\ge5$ the function attached to a cut depends on more than one variable of the rows above $a$, and the reduction to three functions of one variable is lost.

\section{Cancellation layers and the minimum}\label{sec:layers}
For a row $x=(x_1,\dots,x_r)$ of distinct reals put $\Delta_r(x)=\prod_{i<j}(x_j-x_i)$, let $\des(x)$ be its number of descents, and let $d_r=\prod_{j=1}^{r-1}j!$. Define $J_r=\Delta_r/d_r$ and $H_r=|J_r|$.
\begin{lemma}\label{lem:vandermonde}
For $r\ge2$ and a row $b$ of length $r$ with distinct entries,
\[\int_{I(b_1,b_2)\times\cdots\times I(b_{r-1},b_r)}J_{r-1}(a)\dd a=(-1)^{\des(b)}J_r(b).\]
\end{lemma}
\begin{proof}
Reversing the orientation of the intervals with $b_i>b_{i+1}$ produces the sign. The oriented integral of the Vandermonde determinant is, by multilinearity,
\[\frac1{d_{r-1}}\det\Bigl[\int_{b_i}^{b_{i+1}}x^{j-1}\dd x\Bigr]_{i,j=1}^{r-1}=\frac1{d_{r-1}(r-1)!}\det\bigl[b_{i+1}^{\,j}-b_i^{\,j}\bigr]_{i,j=1}^{r-1}=\frac{\Delta_r(b)}{d_r}.\qedhere\]
\end{proof}
For a triangle $T$ of size $n$ with rows $T_1,\dots,T_n$ and $1\le k\le n$ put
\[\varepsilon_k(T)=\sgn\Delta_k(T_k)\prod_{r=2}^k(-1)^{\des(T_r)},\qquad V_{n,k}(s)=\sum_T\varepsilon_k(T),\]
where the sum is over triangles with bottom word $s$. Let $\beta_n(s)$ be the number of permutations of $n$ with word $s$, and $A_n=C_n(\U^{n-1})=N!\prod_{j=1}^n\frac{(j-1)!}{(2j-1)!}$; see \cite{Thrall}.
\begin{theorem}\label{thm:layers}
We have $V_{n,1}=V_{n,2}=C_n$ and $V_{n,n}=A_n\beta_n$. For $2\le k<n$ the number $D_{n,k}(s)=V_{n,k}(s)-V_{n,k+1}(s)$ is a nonnegative even integer. Hence
\begin{equation}\label{eq:layers}
C_n(s)=A_n\beta_n(s)+\sum_{k=2}^{n-1}D_{n,k}(s).
\end{equation}
\end{theorem}
\begin{proof}
Pass to real fillings. Applying Lemma~\ref{lem:vandermonde} repeatedly from the top, the integral of $\prod_{r=2}^k(-1)^{\des(T_r)}$ over the rows above a given row $T_k$ equals $J_k(T_k)$. Thus
\[V_{n,k}(s)=N!\int H_k(T_k)\dd(T_k,\dots,T_n),\]
over rows $k,\dots,n$ that interlace and have bottom word $s$. For $k\le2$ the weight $\varepsilon_k$ is $1$. For $k=n$ the integral of $H_n$ over each of the $n!$ order chambers of the bottom row is the same, and the increasing chamber gives $A_n$, since all signs are then positive.

Let $b=T_{k+1}$ and $\epsilon=(-1)^{\des(b)}\sgn\Delta_{k+1}(b)$. By Lemma~\ref{lem:vandermonde}, $H_{k+1}(b)=\epsilon\int J_k(a)\dd a$, so
\begin{equation}\label{eq:parity}
\int H_k(a)\dd a-H_{k+1}(b)=\int\bigl(|J_k(a)|-\epsilon J_k(a)\bigr)\dd a=2\int_{\sgn\Delta_k(a)=-\epsilon}H_k(a)\dd a\ \ge0 .
\end{equation}
This proves $D_{n,k}\ge0$. The number $H_k(a)$ is also the volume of the interlacing rows above the increasing rearrangement of $a$. So $D_{n,k}(s)/2$ is $N!$ times the volume of a set of $N$ real variables whose defining conditions depend only on their relative order. It is therefore an integer.
\end{proof}
\begin{corollary}\label{cor:min}
$C_n(s)\ge A_n\beta_n(s)$ and $C_n(s)\equiv A_n\beta_n(s)\pmod2$. For $n\ge3$ the words $\U^{n-1}$ and $\D^{n-1}$ are the only minimizers of $C_n$, with $C_n=A_n$; every other word has $C_n(s)\ge2A_n$.
\end{corollary}
\begin{proof}
If $s$ contains both letters, then the path order defined by $s$ has two incomparable elements, so $\beta_n(s)\ge2$.
\end{proof}
By the theorem of Niven and de Bruijn, the first term of \eqref{eq:layers} is maximal exactly at the alternating words. So Conjecture~\ref{conj:main} would follow if each layer $D_{n,k}$ were maximal at the alternating words. We have checked by computer that each $D_{n,k}$ with $2\le k<n\le8$ is maximal there and nowhere else.

\section{Connecting triangles with the same bottom word}\label{sec:connected}
\begin{theorem}\label{thm:connected}
Fix $n\ge2$ and a bottom word $s$. Let $K=(n-1)(n-2)/2$. Any two triangles with bottom word $s$ are connected through such triangles by at most $(2K+1)\binom N2+2K$ moves of the following kinds:
\begin{enumerate}
\item[(i)] exchange the labels $k$ and $k+1$, if the result is an interlacing triangle;
\item[(ii)] if an entry $k+1$ has lower neighbours $k$ and $k+2$ that are not in the bottom row, exchange these two neighbours.
\end{enumerate}
\end{theorem}
\begin{proof}
Record the ascent--descent word of every row of length at least two, with $\U=1$ and $\D=0$. This gives a triangular binary array of size $n-1$. If two neighbouring letters of a row are equal, the letter above them is the same, because $x<y<z$ forces the two parents to lie on the two sides of $y$. Call binary arrays with this property \emph{compatible}. In a compatible array every bit lies weakly between its two lower neighbours. Conversely each compatible array occurs \cite{Sidoli}: build the rows from the top downwards and use the intervals of \eqref{eq:kernel}, which are nonempty by compatibility. The triangles with a given array are the linear extensions of the poset generated by the chains
\[\text{smaller lower neighbour}<\text{entry}<\text{larger lower neighbour}.\]

\emph{Step 1: arrays.} Any two compatible arrays with the same bottom row are connected by at most $2K$ changes of a single bit through compatible arrays. Taking minima upwards from the bottom row gives a least compatible array, so it suffices to connect two arrays $A\le B$ by a chain that changes each of at most $K$ bits once. Colour a cell $1$ if its bit is $1$ in $A$, $2$ if its bit is $1$ only in $B$, and $3$ otherwise. The colour of each cell lies weakly between the colours of its two lower neighbours. Hence we can choose distinct real numbers, in disjoint increasing intervals for the three colours, such that each cell above the bottom lies strictly between its two lower neighbours: choose the bottom entries first, then choose each parent in the intersection of the interval between its children and its prescribed colour interval. Each intersection is nonempty and open. For every threshold the set of cells below it is then a compatible array. Raising the threshold from $A$ to $B$ changes one bit at a time. No bottom bit changes, since no bottom cell has colour $2$.

\emph{Step 2: a fixed array.} Two linear extensions of a poset on $N$ elements are connected by at most $\binom N2$ exchanges of consecutive labels on incomparable elements \cite{KK}. These are moves (i).

\emph{Step 3: changing one bit.} Suppose that two compatible arrays differ in one bit above the bottom row. Their posets differ by the reversal of one chain $u<p<v$, where $u,v$ are neighbours in a row and $p$ is above them. No other element lies between $u$ and $v$ in the first poset. Otherwise there would be a directed path between two of the elements $u,p,v$ that has an outside vertex and avoids the edges of the chain; it would persist after the reversal and close a directed cycle with the reversed chain. So $\{u,p,v\}$ is convex and can be contracted to one element, and some linear extension gives $u,p,v$ consecutive labels $k,k+1,k+2$. Move (ii) exchanges the labels of $u$ and $v$. Any other entry together with its two lower neighbours contains at most one of $u,p,v$, and every other label lies outside $[k,k+2]$, so all other comparisons are preserved. The result belongs to the second array.

Combining the steps, we use at most $2K$ moves (ii) and at most $2K+1$ alignments within a fixed array.
\end{proof}
Both moves are involutions. So a lazy random walk that proposes every potential move index with positive probability from a fixed, state-independent distribution and rejects invalid proposals has the uniform distribution as its unique stationary distribution. We have no bound on its mixing time.

\section{Fixing the gaps of the bottom row}\label{sec:gaps}
Let $K'=N-n$ be the number of cells above the bottom row. Let $\Phi_n(b)$ be the volume of the rows above a bottom row $b$. For $x_1<\dots<x_n$ with gaps $g_i=x_{i+1}-x_i$ put
\[U_s(g)=\sum_{\pi}\Phi_n(x_{\pi(1)},\dots,x_{\pi(n)}),\]
summed over the permutations $\pi$ with word $s$. For a composition $\alpha=(\alpha_1,\dots,\alpha_{n-1})$ of $K'$ into nonnegative parts, let $W_s(\alpha)$ be the number of triangles with bottom word $s$ whose sorted bottom labels are separated by $\alpha_1,\dots,\alpha_{n-1}$ other labels.
\begin{proposition}\label{prop:gap}
We have
\begin{equation}\label{eq:gap}
U_s(g)=\sum_\alpha W_s(\alpha)\prod_{i=1}^{n-1}\frac{g_i^{\alpha_i}}{\alpha_i!},\qquad
C_n(s)=N!\int_{g_i>0,\ \sum g_i<1}\Bigl(1-\sum_ig_i\Bigr)U_s(g)\dd g .
\end{equation}
\end{proposition}
\begin{proof}
All upper entries lie between the smallest and the largest bottom entry. An order chamber with $\alpha_i$ upper entries in the $i$th gap has volume $\prod g_i^{\alpha_i}/\alpha_i!$. This gives the first formula. In the second, $1-\sum g_i$ is the length of the interval available to $x_1$.
\end{proof}
For $s=\U^{n-1}$ the first formula is Postnikov's \cite[Theorem~15.1]{Postnikov}. The measure in \eqref{eq:gap} is symmetric in the gaps, so $U_s$ may be replaced by its average $\Sym U_s$ over permutations of the gaps. For a partition $\lambda$ of $K'$ into $n-1$ nonnegative parts, let $W_s[\lambda]$ be the sum of $W_s(\alpha)$ over the distinct rearrangements $\alpha$ of $\lambda$, and let $M_\lambda(g)$ be the average of $\prod_ig_i^{\lambda_{\sigma(i)}}$ over $\sigma$. Then $\Sym U_s=\sum_\lambda W_s[\lambda]M_\lambda/\prod_i\lambda_i!$.
\begin{proposition}\label{prop:muirhead}
Let $s,t$ be words and $a_\lambda=(W_t[\lambda]-W_s[\lambda])/\prod_i\lambda_i!$. Suppose there are numbers $q_{\lambda\mu}\ge0$, defined for $a_\lambda<0<a_\mu$ and zero unless $\mu$ majorizes $\lambda$, with $\sum_\mu q_{\lambda\mu}=-a_\lambda$ and $\sum_\lambda q_{\lambda\mu}\le a_\mu$. If the last inequality is strict for some $\mu$, then $\Sym U_t>\Sym U_s$ for all positive gaps, and $C_n(t)>C_n(s)$.
\end{proposition}
\begin{proof}
With $r_\mu=a_\mu-\sum_\lambda q_{\lambda\mu}\ge0$,
\[\Sym U_t-\Sym U_s=\sum_\mu r_\mu M_\mu+\sum_{\lambda,\mu}q_{\lambda\mu}(M_\mu-M_\lambda),\]
and $M_\mu\ge M_\lambda$ by Muirhead's inequality \cite[\S2.18]{HLP}.
\end{proof}
\begin{example}\label{ex:seven}
Let $n=7$, $s=\w{UDDUUD}$ and $t=R_2(s)=\w{UDUDDU}$. Here $K'=21$, and $a_\lambda<0$ for exactly three partitions:
\begin{center}\upshape
\begin{tabular}{lrr}
\toprule
$\lambda$&$W_s[\lambda]$&$W_t[\lambda]$\\
\midrule
$(4,4,4,3,3,3)$&53947264992&52418444248\\
$(4,4,4,4,3,2)$&87466733440&86688271376\\
$(5,4,3,3,3,3)$&84828767208&83554610884\\
\bottomrule
\end{tabular}
\end{center}
The transfers
\begin{align*}
(5,4,3,3,3,3)&\leftarrow(5,4,4,3,3,2):\ \tfrac{318539081}{933120},&
(4,4,4,4,3,2)&\leftarrow(4,4,4,4,4,1):\ \tfrac{27914201}{248832},\\
(4,4,4,4,3,2)&\leftarrow(5,4,4,3,3,2):\ \tfrac{3456613}{41472},&
(4,4,4,3,3,3)&\leftarrow(5,4,4,3,3,2):\ \tfrac{28918879}{373248},\\
(4,4,4,3,3,3)&\leftarrow(5,4,4,4,2,2):\ \tfrac{27030619}{62208}
\end{align*}
satisfy Proposition~\ref{prop:muirhead}. So the repair increases the symmetrized volume for every choice of positive gaps, although it does not increase every coefficient.
\end{example}

This does not continue to larger sizes.
\begin{proposition}\label{prop:nine-gap}
For $n=9$, $s=\w{UDDUUDDU}$ and $t=R_2(s)=\w{UDUDDUUD}$, the repair of the first defect lowers the symmetrized volume at equal gaps, although it raises the full count:
\begin{align*}
36!\,U_s(1,\dots,1)&=3690946136984703804545304571014493193689205998431178752,\\
36!\,U_t(1,\dots,1)&=3469254650647686293850289261159297505672485647895084032,\\
C_9(s)&=1921144784265563595866549767392,\\
C_9(t)&=3252376270237376393292660053776.
\end{align*}
\end{proposition}
\begin{proof}
Exact computation; see Section~\ref{sec:enum}.
\end{proof}
By continuity the loss persists for all gap vectors near the equal one. Hence no certificate as in Proposition~\ref{prop:muirhead} exists for this pair.

\section{Exact enumeration}\label{sec:enum}
\subsection{Method}
For a triangle $T$ and $0\le m\le N$ consider the set of cells with labels at most $m$.
\begin{proposition}\label{prop:threshold}
Triangles with bottom word $s$ correspond to chains $\emptyset=Z_0\subset Z_1\subset\dots\subset Z_N$ of sets of cells, each obtained from the previous one by adding a cell, such that
\begin{enumerate}
\item[(a)] if both lower neighbours of a cell are in $Z_m$, or both are not, then the cell itself is in $Z_m$, or is not, respectively;
\item[(b)] if $s_j=\U$ and the $(j+1)$st bottom cell is in $Z_m$, then so is the $j$th, and conversely for $s_j=\D$.
\end{enumerate}
\end{proposition}
\begin{proof}
A violation of \eqref{eq:interlace} or of the bottom word is visible in the set taken just before or just after the relevant cell is added. The converse is clear.
\end{proof}
Counting chains by increasing $m$ gives $C_n(s)$. This recurrence is also described in \cite{Howe}. For the alternating word it involves $27767344$ sets at $n=9$ and $992598528$ at $n=10$. The counts below were obtained with forward programs using exact integer arithmetic. The general counter uses 192-bit values for sizes up to nine; the memory-lean full-triangle counter uses 160-bit unsigned counts. For two palindromic words at size ten the chains were cut in the middle, and 96-bit partial counts, checked for overflow, were joined in 256-bit arithmetic. The results agree with those of separately written earlier programs that remove labels in decreasing order ($n\le9$) or index the sets densely ($n=10$). All of these programs rely on Proposition~\ref{prop:threshold}. The accompanying memory-lean program additionally stops on a count overflow; the archived large-count results are not a fresh execution of this added check.

The gap-weighted computation can be performed modulo four pairwise coprime 61-bit primes (the moduli and residues are included with the data). For the two nine-row equal-gap values of Proposition~\ref{prop:nine-gap}, uniqueness of the reconstructed nonnegative integer follows from \eqref{eq:gap}: each multinomial coefficient $36!/\prod\alpha_i!$ is at most $8^{36}$, so $36!\,U_s(1,\dots,1)\le8^{36} C_9(s)$. This bound is below the product of the four moduli for both words.

\subsection{Two further checks}\label{sec:checks}
The sign $\varepsilon_n$ of Section~\ref{sec:layers} can be accumulated along the chain: when a cell is added, whether it creates a descent in its row, and how many inversions it creates in the bottom row, depend only on the current set. Running the same program with these signs must produce $V_{n,n}(s)=A_n\beta_n(s)$, which is known in closed form. The stored signed results for all count classes reported here agree with this number modulo $2^{32}$. This is a consistency check, not an independent enumeration or a guarantee against every possible counting error.

The second check does not use Proposition~\ref{prop:threshold}. Draw real bottom entries at random, then draw each higher entry uniformly between its two lower neighbours. The product of the interval lengths is an unbiased estimate of the volume in Section~\ref{sec:prelim}. We used a sequential Monte Carlo version, which resamples between rows and is still unbiased.

\subsection{Size nine}\label{sec:nine}
The $256$ words fall into $72$ classes under \eqref{eq:sym}. Their counts are listed in Appendix~\ref{app:nine}. The total, which a separate run without any condition on the bottom word also gives, is
\begin{equation}\label{eq:nine}
\sum_sC_9(s)=208281207764672005131064950713344 .
\end{equation}
The OEIS entry A347608 gives $226788686879114461294165127878656$ for size nine, as of 8 December 2026. Our programs reproduce all earlier entries of the sequence. The sampling estimate, from $100$ runs with $10^6$ particles each, is $2.0843\cdot10^{32}$ with standard error $0.0085\cdot10^{32}$. It agrees with \eqref{eq:nine} and is more than $20$ standard errors below the OEIS value. We conclude that the OEIS value is very likely incorrect. We do not know how the error arose.

\subsection{The maximum through size ten}
\begin{theorem}\label{thm:ten}
Conjecture~\ref{conj:main} holds for $2\le n\le10$. The maximal counts are
\begin{center}\upshape
\begin{tabular}{rr@{\qquad}rr}
\toprule
$n$&$C_n(\w{UDUD}\cdots)$&$n$&$C_n(\w{UDUD}\cdots)$\\
\midrule
2&1&7&2129327925003968\\
3&8&8&22726530931960444539200\\
4&524&9&9207265712141010314418849011840\\
5&425816&10&170875087553760551115151512785493469630144\\
6&6143567544\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
For $n\le9$ all words were counted. For $n=10$ only the $42$ survivors were counted, which suffices by Proposition~\ref{prop:swaps}. They form the twelve classes of Table~\ref{tab:ten}.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lrr}
\toprule
Representative&Words in class&$C_{10}$\\
\midrule
\w{UDUDUDUDU}&2&170875087553760551115151512785493469630144\\
\w{UDUDUDDUD}&4&99543253515637287716001932869448382992624\\
\w{UDUDDUDUD}&4&97132981919445175022486220444983639872528\\
\w{UDDUDUDUD}&4&88797290305844194680830157148983088619888\\
\w{UDUDDUUDU}&4&75568674340735842105574416660607227867360\\
\w{UDUUDUUDU}&2&74416309478597520714843213968301290492480\\
\w{UDDUDDUDU}&4&64899124321797492603141832486288090200448\\
\w{UDDUUDUDU}&4&59109238206595527350526201961273916614224\\
\w{UDDUUDDUD}&4&46906015432990259892421713676632881213536\\
\w{UDDUDUUDU}&4&45520154279952806279297534046441451933008\\
\w{UDDUDDUUD}&4&42596836496943407867579373041998467877456\\
\w{UDDUDUDDU}&2&36713669429782211380047765989501881485856\\
\bottomrule
\end{tabular}
\medskip
\caption{The survivors at size ten.}\label{tab:ten}
\end{table}

Repairing the first defect increases the count for every nonalternating word with $n\le9$ and for every nonalternating survivor with $n=10$. The smallest ratio at size nine is $1.1476\ldots$, for $\w{DUDDUDDD}\to\w{DUDUDUUU}$. Among survivors at size ten it is $1.2601\ldots$, for $\w{UDUUDDUUD}\to\w{UDUDUUDDU}$.

\section{Comparisons that fail}\label{sec:limits}
None of the following statements contradicts Conjecture~\ref{conj:main} or the hypothesis of Proposition~\ref{prop:reduction}.
\begin{proposition}[arbitrary defects]\label{prop:arbitrary}
Repairing a defect other than the first can lower $C_n$. At size nine this happens for the two pairs
\begin{center}\upshape
\begin{tabular}{lr}
\toprule
$s$ and its repair&$C_9$\\
\midrule
\w{DDDUDDUU}&139094892193336605246053802128\\
\w{DDDUDUDD}&131292845430852902348800284880\\
\midrule
\w{DDUDDUUD}&1528480542809243271175020222736\\
\w{DDUDUDDU}&1476722099958343513310729617088\\
\bottomrule
\end{tabular}
\end{center}
and the pairs obtained by complementing both words, or by reversing the source and reversing and complementing the repaired word, or by both operations; no other repaired pairs have a decrease. At size ten it also happens between survivors: for $s=\w{DUDDUUDDU}$ and $R_5(s)=\w{DUDDUDUUD}$ the counts in Table~\ref{tab:ten} have ratio $C_{10}(s)/C_{10}(R_5(s))=1.0304\ldots$.
No such pair exists for $n\le8$.
\end{proposition}
\begin{proposition}[fixed bottom labels]\label{prop:bottomset}
For every odd $n\ge5$ there is a set $B$ of $n$ labels that is the set of bottom labels of some interlacing triangle but of none with an alternating bottom word.
\end{proposition}
\begin{proof}
Let $n=2k+1$. Choose distinct reals $c_1,\dots,c_{k+1}$ in $(-1,1)$ and $d_1,\dots,d_k$ outside $[-1,1]$, with at least one $d_i<-1$ and one $d_i>1$. Take the bottom row $c_1,d_1,c_2,\dots,d_k,c_{k+1}$. Each parent of two bottom entries can be chosen outside $[-1,1]$. In every higher row both lower neighbours are outside $[-1,1]$, and so is part of the interval between them. Fill the triangle in this way with distinct values and replace them by ranks. The labels of the $c_i$ are then $k+1$ consecutive integers. In any triangle with the same bottom set, two of these labels cannot be adjacent, because no label would be left for the entry above them. So they occupy the odd positions. The remaining bottom labels occupy the even positions, some below and some above the block, whereas in an alternating word the even positions are all peaks or all valleys.
\end{proof}
For example, $B=\{1,9,10,11,15\}$ occurs for $264$ triangles with each of the words $\w{UDDU}$ and $\w{DUUD}$ and for no others.
\begin{proposition}[fixed second row]\label{prop:parent}
Let $n\ge5$, let $A$ be the alternating word starting with $\U$ and let $S=R_2(A)$, using the same suffix-complement operation to introduce a defect. This is a survivor with one defect. On rows $a$ of $n-1$ distinct entries with $E(a)>0$ the ratio
\[\frac{L_S(a)+L_{\cl S}(a)}{L_A(a)+L_{\cl A}(a)}\]
is unbounded.
\end{proposition}
\begin{proof}
Here $R_2$ complements the letters from the third on, so $S=\w{UDDU}\cdots$. Take \[(a_1,a_2,a_3,a_4)=(1-2\epsilon,1-\epsilon,2\epsilon,\epsilon),\] and, for $n\ge6$, fixed distinct $a_5,\dots,a_{n-1}\in(1/3,2/3)$. By \eqref{eq:kernel}, $L_S(a)>0$ and
\[\frac{L_{\cl A}(a)}{L_S(a)}=\frac{2\epsilon}{1-3\epsilon}.\]
The quotient $L_A(a)/L_S(a)$ equals $\frac{2\epsilon(1-2\epsilon)}{(1-3\epsilon)(1-\epsilon)}$ for $n=5$. For $n\ge6$ it is $\frac{2\epsilon(1-2\epsilon)}{(1-3\epsilon)(1-a_5)}$ times $n-5$ factors, each at most $2$. Both quotients tend to $0$ with $\epsilon$. Since adjacent entries of $a$ are distinct, $E(a)>0$.
\end{proof}
So no proof can compare the integrands in \eqref{eq:transfer} pointwise in favour of alternation, even up to a constant factor and after pairing complementary words. Fixing only the word of the second row fails as well. At size five there are $6468$ triangles with bottom word $\w{UDDU}$ and second word $\w{DDD}$, but $5918$ with bottom word $\w{UDUD}$, and also $5918$ with $\w{DUDU}$, and the same second word.
\begin{proposition}[fixed central labels]\label{prop:axis}
For every odd $n\ge5$ the set $\{3,4,6,8,\dots,n+1\}$ is the set of labels on the vertical axis of some interlacing triangle, but of none with an alternating bottom word.
\end{proposition}
\begin{proof}
From an entry in row $r$ one can descend to the bottom through $n-r$ strictly smaller entries, so it is at least $n-r+1$. This forces the axis labels, from the top, to be $n+1,n-1,\dots,6$, followed by $3$ and $4$ in some order. If the bottom word alternates, the central bottom entry $x$ is a strict local extremum. Then its two parents lie on the same side of $x$, and the axis entry above them lies strictly between them. So the last two axis labels differ by at least $2$, a contradiction.

For existence start with the triangle
\[\begin{array}{c}6\\5\quad12\\8\quad4\quad13\\10\quad7\quad2\quad14\\9\quad11\quad3\quad1\quad15\end{array}\]
Given a triangle of odd size $n$ with $N$ labels and the required axis set, replace each label $x>n+1$ by $x+2$ and place the result in the centre of rows $3,\dots,n+2$ of a triangle of size $n+2$. Put $n+3$ in row $1$ and $n+2,N+3$ in row $2$. In row $r\ge3$ put $N+r+1$ at the left end and $N+n+r+1$ at the right end. The new end labels exceed all inner labels and increase downwards on each side, so \eqref{eq:interlace} holds, and all labels are used once.
\end{proof}
\begin{proposition}[normalized counts]\label{prop:normalized}
The inequality $C_n(s)/\beta_n(s)\le C_n(A)/\beta_n(A)$, with $A$ alternating, holds for all words with $3\le n\le9$. It fails for $n=10$ and $s=\w{DUDDUDDUD}$, where $\beta_{10}(s)=19241$ and $\beta_{10}(A)=50521$.
\end{proposition}
\begin{remark}[two small obstructions]\label{rem:small}
(a) The sets in Proposition~\ref{prop:threshold} form a graph, with an edge for each added cell. For $n=5$ the graphs of $\w{UDDU}$ and $\w{UDUD}$ have $312$ and $462$ vertices. Yet there is no injective map from the first to the second that preserves cardinality and edges. The first graph has a vertex of cardinality five with three lower and five upper neighbours, and the second has no vertex of cardinality five with at least that many of each.

(b) For $n=3$ suppose that the absolute values of the six entries are prescribed to be $1$ in row one, $5,3$ in row two and $6,2,4$ in row three, with free signs. By \eqref{eq:interlace} each entry of row two has the sign of the outer bottom entry below it, and the two entries of row two have opposite signs. So the outer bottom entries have opposite signs. They exceed the middle entry in absolute value, so the bottom row is monotone. Hence maps that preserve distances to a centre cannot reach the alternating words.
\end{remark}

\section{Open questions}
\begin{question}
Does repairing the first defect of a nonalternating survivor always increase $C_n$? By Proposition~\ref{prop:reduction} this would prove Conjecture~\ref{conj:main}.
\end{question}
\begin{question}
Is each layer $D_{n,k}$ maximal exactly at the alternating words? This would also prove the conjecture.
\end{question}
\begin{question}
Does Theorem~\ref{thm:strips} hold for strips of height five and every width? More generally, for which $h$ does every repair increase $C_{h,n}$ for all $n\ge h$? By Proposition~\ref{prop:arbitrary} this fails for $h=9$, and for $h=10$.
\end{question}
\begin{question}
Is $\Sym U_s\le\Sym U_A$ for every word $s$, with $A$ alternating? The comparison with the alternating word is not affected by Proposition~\ref{prop:nine-gap}.
\end{question}

\appendix
\section{The height-four certificate}\label{app:cert}
\subsection*{The operators}
Let $m=\min(c,y)$, $v=1-\max(c,y)$ and $B(x)=\frac{x^2}2-\frac{x^3}3$. The map $S$ sends $(f,g,k)$ to $(f^*,g^*,k^*)$ with
\begin{align*}
f^*(c)&=\int_0^c\Bigl(\tfrac12(c-y)^3f(y)+(c-y)^2g(y)\Bigr)\dd y,\\
g^*(c)&=\int_0^c\Bigl(\tfrac16(c-y)^4f(y)+\tfrac12(c-y)^3g(y)\Bigr)\dd y,\\
k^*(c)&=\int_0^1|y-c|\Bigl(\bigl(\tfrac12(1-y)v^2-\tfrac13v^3\bigr)f(y)+\tfrac12v^2g(y)\Bigr)\dd y.
\end{align*}
With $\hat f(y)=f(1-y)$ and $\hat k(y)=k(1-y)$, the map $X$ sends $(f,g,k)$ to
\begin{align*}
f^*(c)&=\tfrac12\int_0^1|y-c|\,m^2\hat f(y)\dd y+\int_0^c(c-y)^2\hat k(y)\dd y,\\
g^*(c)&=\int_0^1|y-c|\bigl(\tfrac12cm^2-\tfrac13m^3\bigr)\hat f(y)\dd y+\tfrac12\int_0^c(c-y)^3\hat k(y)\dd y,\\
k^*(c)&=\int_c^1(y-c)\bigl(B(y)-B(c)\bigr)\hat f(y)\dd y+\tfrac12\int_0^1|y-c|\,v^2\hat k(y)\dd y.
\end{align*}
As a test, the resulting formulas for $C_{3,n}(s)$ and $C_{4,n}(s)$ were compared with direct counts for every word and every cut with $n\le7$, using complementation to reduce to words beginning with $\U$.
\subsection*{The verification}
Applied to $P_\theta$ or $\delta_\theta$, these maps produce functions that are polynomial in $(c,\theta)$ on either side of $c=\theta$ or of $c=1-\theta$, where the two break lines alternate with each application of $X$. Properties (M) and (G) are equivalent to $cf'-f\ge0$ and $cg'-g\ge0$ on each piece, since $f$ and $g$ are continuous. The function $T(t)$ is polynomial in $(t,\theta)$ on the regions cut out by $t=\theta$, $t=1-\theta$ and $\theta=\frac12$; these regions are divided into triangles. A polynomial of degree $d$ is written there as a homogeneous polynomial of degree $d$ in barycentric coordinates. If all coefficients are nonnegative and not all are zero, the polynomial is nonnegative on the triangle and positive in its interior. For the non-strict checks a zero polynomial is also permitted. If the coefficient test fails, the triangle is bisected and the test is repeated. For $XS(P_\theta,0,0)$ and $XS(0,P_\theta,0)$ the polynomials in (M) and (G) vanish to high order at the corner $(c,\theta)=(0,1)$. There we substitute $c=x(1-\theta)$ or $1-\theta=xc$ with $0\le x\le1$, divide by the common power, and test on the unit square. All tests succeed, with at most $13$ successive bisections. The program uses rational arithmetic only and runs in a few seconds. It is included as \texttt{anc/py/height4\_certificate.py}.

\section{Counts at size nine}\label{app:nine}
One representative of each of the $72$ classes under \eqref{eq:sym} is listed, with the number of words in the class. The counts sum, with these multiplicities, to \eqref{eq:nine}.
\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}{lcr@{\quad}lcr}
\toprule
Word&Size&$C_9$&Word&Size&$C_9$\\
\midrule
\endhead
\bottomrule
\endfoot
\w{UDDDDDDD}&4&38344293915699101264 & \w{UDUDUDDD}&4&417215948999217369692555321184\\
\w{UDDDDDDU}&2&126551488122926118988384 & \w{UDUDUDUD}&2&9207265712141010314418849011840\\
\w{UDDDDDUD}&4&139893108565256064163266336 & \w{UDUDUDUU}&4&3354876290108381241828990806192\\
\w{UDDDDDUU}&4&17552203226033403547148496 & \w{UDUDUUDD}&4&1915796581609817615554028327424\\
\w{UDDDDUDD}&4&10813509912526984754184690416 & \w{UDUDUUDU}&4&5290202598350778360543292037600\\
\w{UDDDDUDU}&4&24192016198777591558531012400 & \w{UDUDUUUU}&4&15018427573418521885074538992\\
\w{UDDDDUUD}&4&6528537871556625252667642032 & \w{UDUUDDDD}&4&5800519540605044017732766304\\
\w{UDDDDUUU}&4&180691531926615717468020000 & \w{UDUUDDUD}&2&3949666468055897200157580344992\\
\w{UDDDUDDD}&4&48432131698707819554704685680 & \w{UDUUDDUU}&4&1409892045573455415511515386736\\
\w{UDDDUDDU}&4&529656650833285680518186352528 & \w{UDUUDUDD}&4&1925643309534612099193069797648\\
\w{UDDDUDUD}&4&690529672704488308157986692256 & \w{UDUUDUUU}&4&363545783662567728394012011808\\
\w{UDDDUDUU}&4&290489363910512251123633094704 & \w{UDUUUDDD}&4&18568526367233076199111927888\\
\w{UDDDUUDD}&4&121176538460539919351536096560 & \w{UDUUUDUU}&4&462441346077409407885033482528\\
\w{UDDDUUDU}&4&383497745701775959096577991888 & \w{UDUUUUDD}&4&5720138699241187641911897088\\
\w{UDDDUUUD}&2&21090517504559080248130746368 & \w{UDUUUUDU}&2&32081834878756911503324693376\\
\w{UDDDUUUU}&4&194673442228805633528152368 & \w{UDUUUUUU}&4&156673166284967226833296\\
\w{UDDUDDDD}&4&11261326733632139835343904656 & \w{UUDDDDDD}&4&14857991141287063309280\\
\w{UDDUDDUD}&4&3610647657402351976920271952672 & \w{UUDDDDUU}&2&936196644889663679787235392\\
\w{UDDUDDUU}&4&1387174287485742661955067447728 & \w{UUDDDUDD}&4&121368772943138341239144579264\\
\w{UDDUDUDD}&4&1476722099958343513310729617088 & \w{UUDDDUUU}&4&3924817967326812750756659152\\
\w{UDDUDUDU}&4&4689605133587137229956177577392 & \w{UUDDUDDD}&4&139094892193336605246053802128\\
\w{UDDUDUUD}&2&2340104277451661701598425434368 & \w{UUDDUDUU}&4&718107046204657926619897468416\\
\w{UDDUDUUU}&4&242080096004373163145276250960 & \w{UUDDUUDD}&2&492632068366441553310997613216\\
\w{UDDUUDDD}&4&122859737552617961950389538464 & \w{UUDDUUUU}&4&1630313255631328418954183872\\
\w{UDDUUDDU}&2&1921144784265563595866549767392 & \w{UUDUDDDD}&4&6825385207157274327832419888\\
\w{UDDUUDUD}&4&3252376270237376393292660053776 & \w{UUDUDUDD}&2&1160259178076904012820399387104\\
\w{UDDUUDUU}&4&1528480542809243271175020222736 & \w{UUDUDUUU}&4&131292845430852902348800284880\\
\w{UDDUUUDD}&4&99054627040739359687127733712 & \w{UUDUUDDD}&4&110720394946565786046407645552\\
\w{UDDUUUDU}&4&416974262483458898033439612032 & \w{UUDUUDUU}&2&1092557290169833278663181506400\\
\w{UDDUUUUU}&4&21684918931792178912301872 & \w{UUDUUUUU}&4&49051928641647688976002048\\
\w{UDUDDDDD}&4&118713791818447992279590256 & \w{UUUDDDDD}&4&406871789106061378210672\\
\w{UDUDDDUD}&4&977268755670204783418807967632 & \w{UUUDDUUU}&2&6825937635087259864490071136\\
\w{UDUDDDUU}&4&258165692562729826857704308528 & \w{UUUDUDDD}&2&26152035005110618408595166208\\
\w{UDUDDUDD}&4&2420605792357908079026404871824 & \w{UUUDUUUU}&4&919795416471461826860882272\\
\w{UDUDDUDU}&2&5391478038893963187298289302816 & \w{UUUUDDDD}&2&1161896730119518332605312\\
\w{UDUDDUUU}&4&231283059192515656017874976256 & \w{UUUUUUUU}&2&3973186258569120\\
\end{longtable}
\endgroup

\section*{Data and code}
The source archive contains the standalone mathematical verification programs, count tables, exact certificate, and reproduction instructions in \texttt{anc/}. The Python program \texttt{anc/verify.py} restores the plain-text data and the C++17 source files (included verbatim as readable Python string data, except for the additional overflow guard described in Section~\ref{sec:enum}) into a separate local directory and compiles the counters. Run \texttt{python3 -E -B anc/verify.py} from the extracted archive to check the certificate, the small computations and the stored tables. The program does not rerun the full nine- and ten-row enumerations by default; commands for those runs are included in the accompanying instructions. A C++17 compiler with \texttt{\_\_int128} support and Python 3.10 or later are required; NumPy is used for an optional numerical cross-check. The exact height-four certificate can also be checked using Python's standard library alone, with \texttt{python3 -E -B anc/py/height4\_certificate.py}.

\section*{Use of AI tools and software}
John Adrian Newman initiated and directed this investigation and provided SATbeam, a constraint-solving system of his invention. OpenAI GPT contributed mathematical reasoning, proof development, computational algorithms, experiments and manuscript preparation. SATbeam contributed to mathematical exploration, hypothesis testing and verification. Anthropic Claude carried out a separate AI-assisted audit, reproduced the principal computational results and developed additional proofs. The proofs of Theorem~\ref{thm:strips} for $h=3$ and $h=4$ presented here were developed in that audit. Earlier GPT-assisted work had proved the height-three maximum theorem and presented a separate computer-assisted proof of the height-four maximum theorem via first-defect improvement restricted to survivor words. The earlier height-four proof was not supplied for Claude's audit. The proof presented here establishes the stronger all-defect statement at height four. The mathematical computations and the exact certificate accompanying this paper do not depend on SATbeam's implementation. The work has undergone AI-assisted technical verification, but has not yet undergone independent human mathematical peer review. The author is responsible for the submission and for accurately disclosing its provenance. Some parts of this contribution, but not all, have been checked and understood by the author. The author understands the principal results and research methodology; a complete personal verification or understanding of every proof step is not claimed. The AI systems and the solver are not authors.

\end{document}